\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=155mm,textheight=223mm,centering,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Ordinary powers of generic Gaussian ideals},
 pdfauthor={a1gaoshanlaiyige}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\bbone}{\mathbf 1}
\newcommand{\ba}{\mathbf a}
\newcommand{\bD}{\mathbf D}
\newcommand{\emp}{\varnothing}
\newcommand{\sm}{\setminus}
\newcommand{\ideal}{\mathfrak m}
\newcommand{\M}{\mathcal M}

\newcommand{\Symb}{\mathcal S}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Soc}{Soc}
\DeclareMathOperator{\Hom}{Hom}
\title{Ordinary powers of generic Gaussian ideals}
\author{a1gaoshanlaiyige}
\date{28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a subset intersection formula for every ordinary power of the
content ideal of a product of finitely many generic univariate polynomials.
The formula holds over any commutative ring with identity. Over a
nonzero ring, if all degrees are positive, every nonempty subset is
indispensable. Over a field the resulting decomposition
is primary, and the quotient on the variables of each component is level
of type $\binom{s+d-1}{d}$, where $s$ is the power and $d$ is the sum
of the polynomial degrees in that subset. In particular the first power
gives Gorenstein quotients. We prove these assertions using a basis obtained
by merging pairs of factors and a trace on labelled partitions of roots.
We also determine the effect of independent generic constants and give an
exact condition on the base ring for the displayed ideals to be primary.
\end{abstract}

\section{The intersection and the component algebras}

Let $k$ be a nonzero commutative ring with identity. For a finite nonempty
set $I$ and integers $m_i\ge 0$, take independent indeterminates $x_{ir}$
and put
\[
 R_S=k[x_{ir}\mid i\in S,\ 0\le r\le m_i],\qquad R=R_I,\qquad
 f_i(T)=\sum_{r=0}^{m_i} x_{ir}T^r .
\]
The content $c(F)$ of a polynomial is the ideal generated by its
coefficients. For $S\subseteq I$ write
\[
 d_S=\sum_{i\in S}m_i,\qquad C_S=c\Big(\prod_{i\in S} f_i\Big)
 \ \text{in } R_S .
\]
Thus $R_\emp=k$ and $C_\emp=k$. For each integer $s\ge 1$ define
\begin{equation}\label{eq:LS}
 L_S(s)=\sum_{\emp\ne W\subseteq S} C_W^{\,s+d_{S\sm W}} R_S ,
 \qquad A_S(s)=R_S/L_S(s).
\end{equation}
All powers are ordinary ideal powers. The empty sum gives $L_\emp(s)=0$.
When the ambient ring is clear we suppress extension of ideals.
Let $P=\{i\mid m_i>0\}$ and $J=I\sm P$. For $j\in J$ put $\alpha_j=x_{j0}$.

\begin{theorem}\label{thm:main}
In $R$ one has
\begin{equation}\label{eq:main}
 C_I^s=\bigcap_{\emp\ne S\subseteq I} L_S(s)R
 =\Big(\bigcap_{\emp\ne Q\subseteq P}L_Q(s)R\Big)
     \cap\Big(\bigcap_{j\in J}(\alpha_j^s)R\Big).
\end{equation}
An empty intersection means $R$. Every term on the right is indispensable
even in the middle intersection. For each nonempty $S$ the ideal $L_S(s)R$
is primary if and only if the zero ideal of $k$ is primary. Under this
condition the rightmost intersection is an irredundant primary
decomposition with distinct radicals.
\end{theorem}

The equality of ideals also holds over the zero ring, trivially.
The component algebras in \eqref{eq:LS} carry the block grading in which
each $x_{ir}$ has degree the $i$th coordinate vector. For $S\ne\emp$ set
\[
 D_i(S)=s+d_S-1-m_i \quad (i\in S),\qquad
 \bD(S)=(D_i(S))_{i\in S}.
\]
The singleton terms in \eqref{eq:LS} force all surviving multidegrees
into the box $0\le\ba\le\bD(S)$, with inequalities taken coordinatewise.

\begin{theorem}\label{thm:level}
For every nonempty $S$, the algebra $A=A_S(s)$ is finite free over $k$,
with a homogeneous basis defined over $\Z$. Write $\bD=\bD(S)$.
Its top piece $A_{\bD}$ is free of rank $\binom{s+d_S-1}{d_S}$.
For $0\le\ba\le\bD$ the multiplication map
\begin{equation}\label{eq:detection}
 A_{\ba}\longrightarrow\Hom_k(A_{\bD-\ba},A_{\bD})
\end{equation}
is split injective. Over a field, $\Soc A=A_{\bD}$. Thus $A$ is level
in the total grading and is Gorenstein exactly when $s=1$ or $d_S=0$.
\end{theorem}

Here level means that the socle of the standard graded Artin algebra
is concentrated in one total degree. We use the usual criterion that a
commutative Artin local algebra over its residue field is Gorenstein
exactly when its socle has dimension one. The quotient in
Theorem~\ref{thm:level} involves only variables in $S$. Adjoining
outside variables usually destroys the Artin property.

\subsection*{Earlier work}

Corso, Vasconcelos and Villarreal \cite[Theorems 6 and 7]{CVV} gave the
two- and three-factor first-power decompositions. In particular their
seven terms for three factors over a field are exactly the $L_S(1)R$
in \eqref{eq:main} for positive degrees. They proved the two-factor
Gorenstein assertion and reported experimental evidence for the
three-factor algebra in Remark~8. Kustin's seminar abstract \cite{K}
formulates the latter assertion as a conjecture. It discusses a proof
in the two-factor case. Corso and Glaz \cite[\S5, after Theorem 5.2]{CG}
also reported analogous first-power decompositions for arbitrary finite
lists and discussed the Gorenstein question. Theorem~\ref{thm:level}
in particular gives the three-factor assertion over every field.

The binary standard monomials used below are those of Bruns and
Guerrieri \cite[Theorem 1 and Remarks 5(b)]{BG} after reversing the
variable indices. In their notation take $m+1,n+1$ variables in the
two groups and $Y_r=x_{m+1-r}$, $Z_t=y_{n+1-t}$. Their result
permits more general weights. Their
Corollaries 3 and 4 treat the corresponding diagonal modules over a
field. We include direct proofs for the particular coefficient action
and integral pairings needed here. For every $s$ the two-factor
intersection follows readily from the Dedekind--Mertens formula, as
explained below. We make no assertion of priority or completeness of
the literature survey.

\subsection*{Plan of proof}

Until Section~\ref{sec:constants} all $m_i$ are positive. The same
basis will be used for every $s$. Its vectors are indexed by successive
mergers of overlapping integer intervals. The leftmost endpoint controls
membership in $C_I^s$. The rightmost endpoint selects a space on which
multiplication followed by a trace detects all nonzero vectors.
Cutting the ordered intervals between these two regimes yields a direct
sum of the ambient module. It gives both the intersection and a basis
of each $A_S(s)$.

\section{A two-factor calculation}

Write $F=\sum_{r=0}^m x_rT^r$, $G=\sum_{r=0}^n y_rT^r$, with
$m,n\ge1$. Let $B=k[x_0,\ldots,x_m,y_0,\ldots,y_n]$ with its
bigrading and $C=c(FG)$. Negative homogeneous degrees always denote zero
spaces. For $0\le i\le n$ and $0\le j\le m$ let $\M_{ij}$ be all
monomials of bidegree $(i,j)$ in
\begin{equation}\label{eq:marks}
 x_j,\ldots,x_m,\qquad y_0,\ldots,y_{n-i}.
\end{equation}
We call these monomials the marks of the pair.

\begin{lemma}\label{lem:marks}
Inside the indicated rectangle $\M_{ij}$ gives a $k$-basis of
$(B/C)_{i,j}$. Outside it every mixed piece ($i,j>0$) vanishes.
Every pure piece is unchanged by passage to the quotient.
\end{lemma}
\begin{proof}
First let $k$ be a field. Encode a functional $\lambda$ on $B_{i,j}$
by the polynomial
\[
 \lambda\Big(\prod_{p=1}^{i}F(u_p)\prod_{q=1}^{j}G(v_q)\Big),
\]
where $\lambda$ is applied coefficient by coefficient. Each ordered
choice of exponents records exactly the value on the corresponding
coefficient monomial. The image is precisely the space of separately
symmetric polynomials with individual degree bounds $m$ in the $u$'s and
$n$ in the $v$'s. No factorial occurs.

Killing $C_{i,j}$ is equivalent to vanishing after the formal substitution
$u_p=v_q$ for every pair $p,q$. Indeed, the coefficients after any one
such substitution are the values on a coefficient of $FG$ times all
complementary coefficient monomials. The distinct linear factors are
relatively prime in pairs, so the encoded polynomial must be divisible by
\[
 E_{ij}(u,v)=\prod_{p=1}^{i}\prod_{q=1}^{j}(u_p-v_q).
\]
The residual factor is separately symmetric, with bounds $m-j$ and
$n-i$. This proves the mixed vanishing. For degrees in the rectangle,
a basis of residual factors consists of sums over distinct monomials
in each orbit under the two permutation groups.

Order the $u$'s first, then the $v$'s, and use lexicographic order.
Multiplication by $E_{ij}$ shifts each leading $u$ exponent up by $j$
and preserves the leading $v$ exponents, with leading coefficient one.
These leading slots, sorted within each group, are exactly the
monomials in \eqref{eq:marks}. Restriction to those slots therefore has
a triangular matrix with ones on the diagonal. This gives the asserted
basis by duality. The pure pieces are clear from the bidegrees of the
generators of $C$.

Over $\Z$ the cokernel of the proposed generators in each quotient
piece is finitely generated. Its reduction modulo every prime vanishes
by the field argument, since the quotient presentation commutes with
base change. Thus the cokernel is zero. Independence follows over $\Q$,
as the source is free over $\Z$. Tensoring this basis description with
$k$ proves the claim.
\end{proof}

\begin{corollary}[Dedekind--Mertens in the required form]\label{cor:DM}
For any polynomials $F,G$ with degree bounds $m,n\ge1$ over a
commutative ring, writing $M=c(F)$ and $N=c(G)$, one has
\[
 M^sN^{s+m}=c(FG)^s N^m .
\]
\end{corollary}
\begin{proof}
In the generic ring the vanishing in degree $(1,m+1)$ gives
$MN^{m+1}=CN^m$, because the generators of $C$ have degree $(1,1)$.
Specialize the indeterminates in the universal identity over $\Z$
to the given coefficients, extending the ideals to the target ring. Iterating this equality $s$ times
gives the result. Compare \cite[Corollary 2]{BG}.
\end{proof}

For instance, in the generic two-factor ring $C^s\subseteq M^s\cap N^s$.
Modulo $C^s$ the required reverse inclusion for
$M^s\cap N^s\cap(C^s+M^{s+n}+N^{s+m})$ reduces to intersecting
$M^s\cap N^s$ with $M^{s+n}+N^{s+m}$. The latter intersection equals
$M^{s+n}N^s+M^sN^{s+m}$ by inspection of monomials, and both summands
lie in $C^s$ by Corollary~\ref{cor:DM} and its version with $F,G$ exchanged.

\begin{lemma}[Free diagonal module]\label{lem:diag}
Let $a,b\in\Z$ satisfy $-m\le a-b\le n$. Let $U=k[z_0,\ldots,z_{m+n}]$
act via the substitution $\iota$ taking $z_r$ to the coefficient of $T^r$
in $FG$. For every $t\in\Z$ there is a direct sum
\begin{equation}\label{eq:split}
 B_{a+t,b+t}=
 \bigoplus_{w=\max(a-n,b-m)}^{\min(a,b)}
 \ \bigoplus_{u\in\M_{a-w,b-w}} u\,\iota(U_{w+t}) .
\end{equation}
Each summand is a copy of the indicated homogeneous piece of $U$.
Together these maps give a graded free $U$-module decomposition along
the whole diagonal indexed by $t$.
\end{lemma}
\begin{proof}
Work over $\Z$. Modulo $(z_0,\ldots,z_{m+n})$ the diagonal has the
basis of Lemma~\ref{lem:marks}, since even its pure pieces have indices
in the rectangle $0\le i\le n$, $0\le j\le m$. A mark with
$(i,j)=(a-w,b-w)$ lies at $t=-w$. Lifting the marks generates the
diagonal over $U$ by induction from the least $t$ with both degrees
nonnegative. At each step the difference after lifting is a sum of
coefficients of $FG$ times elements at the preceding step.

Set $\delta=a-b$. With binomial coefficients outside their range
interpreted as zero, the number of marks on this diagonal is
\[
 \sum_{i}\binom{m+\delta}{i}\binom{n-\delta}{n-i}
 =\binom{m+n}{n}.
\]
Indeed $j=i-\delta$ in \eqref{eq:marks}. Over $\Q$, the proposed
free source and the target have dimension polynomials in $t$ for
large $t$ with the same leading term $t^{m+n}/(m!n!)$. For the target
this follows by expanding
$\binom{a+t+m}{m}\binom{b+t+n}{n}$. Any nonzero homogeneous element
of the kernel would generate a shifted copy of the polynomial ring
over $\Q$ inside the free source. Its contribution would already have
positive leading coefficient in degree $m+n$, a contradiction.
The integral kernel vanishes by torsion-freeness of the source.
Base change now gives \eqref{eq:split} and the asserted module action.
\end{proof}

\section{Merging intervals and detecting powers}

For each block of polynomial degree $m_i$ and coefficient degree $a_i$
draw the closed interval $[a_i,a_i+m_i]$. The block carries its label
$\{i\}$. Later blocks have labels given by disjoint subsets of $I$ and
polynomial degree equal to the sum of their constituent degrees.
Fix once and for all a total priority order on unordered pairs of
disjoint nonempty subsets of $I$, with a choice of first and second
member in each pair. For sublists use the restricted order. When a
label is itself a union, continue to use its actual subset of $I$ in
applying this rule.

\begin{definition}\label{def:history}
Whenever two intervals meet, take the first meeting pair in that
priority order. Write its intervals as $[a,a+m]$ and $[b,b+n]$ in the
chosen orientation. They meet exactly when $-m\le a-b\le n$.
Choose an integer $w$ and a mark $u$ with
\begin{equation}\label{eq:w}
 \max(a-n,b-m)\le w\le\min(a,b),\qquad u\in\M_{a-w,b-w}.
\end{equation}
Replace the pair by one block, labelled by the union, with interval
$[w,w+m+n]$ and a fresh generic polynomial of degree $m+n$.
Record the mark and the substitution of the product of the old
polynomials for this fresh polynomial. Continue until all intervals
are disjoint. We call the resulting record a history.
\end{definition}

The range in \eqref{eq:w} is precisely the condition that the new
interval contain both old intervals. A history gives basis vectors
as follows. Take a coefficient monomial of degree equal to the start
of each final interval in the variables of that block. Multiply them
and undo the mergers in reverse order, performing the recorded
substitutions and multiplying by each recorded mark. A negative final
start gives no vector. In particular a negative intermediate start
can never produce a vector, since every containing interval starts
at least as far to the left.

\begin{lemma}\label{lem:action}
These vectors form a basis of $(R_I)_{\ba}$ over $k$. Along the
diagonal $\ba+t\bbone$, the history with every start shifted by $t$
has the same marks. On that family of summands the coefficients of
$\prod_i f_i$ act by the corresponding coefficients of the product of
the final generic polynomials.
\end{lemma}
\begin{proof}
At the first merger apply Lemma~\ref{lem:diag} and tensor with the
remaining blocks. Apply it again to the smaller list for each $w$ and
each mark. The list shortens at every merger and a disjoint list has
the usual monomial basis. The choices of meeting pair are unchanged
by translation, and \eqref{eq:w} translates by $t$, leaving the
mark degrees unchanged. This identifies the histories formally even
when a summand is zero in some degrees.

For the action, let $H$ be a polynomial in the smaller list and $c$
a product coefficient in that list. In the original list multiplication
by the corresponding coefficient takes $u\,\iota(H)$ to
$u\,\iota(cH)$, with $\iota$ acting identically on the other blocks.
The mark remains unchanged. Repeating this identity gives the action
claimed. This argument only concerns coefficients of the full product.
\end{proof}

\begin{proposition}[Left endpoint]\label{prop:left}
A basis of $(C_I^s)_{\ba}$ consists of the history vectors whose
leftmost final start is at least $s$.
\end{proposition}
\begin{proof}
The power in degree $\ba$ is spanned by products of $s$ full-product
coefficients times $(R_I)_{\ba-s\bbone}$. By Lemma~\ref{lem:action}
its image in each history comes from the same history shifted by $-s$.
If the first start is less than $s$, that source is zero.

Conversely let the final blocks have starts $w_1<\cdots<w_\ell$ and
polynomial degrees $M_1,\ldots,M_\ell$, with $w_1\ge s$. Put
$p_j=\sum_{h<j}M_h$. Disjointness implies $w_j\ge s+p_j$.
In the generic ring on these final blocks let $J_j$ be the content
of block $j$ and $P_j$ the content of the product through block $j$.
For $j\ge2$, Corollary~\ref{cor:DM} gives
\[
 P_{j-1}^{\,s}J_j^{\,s+p_j}=P_j^sJ_j^{p_j}\subseteq P_j^s.
\]
Starting with $J_1^{w_1}\subseteq P_1^s$ this proves
$\prod_j J_j^{w_j}\subseteq P_\ell^s$. Every final monomial of
multidegree $(w_1,\ldots,w_\ell)$ therefore lies in $P_\ell^s$.
Taking homogeneous parts expresses it using products of $s$ coefficients
times the piece at $(w_1-s,\ldots,w_\ell-s)$. Lemma~\ref{lem:action}
transports this expression to the original summand.
\end{proof}

\begin{example}\label{ex:binary}
For two linear factors in bidegree $(1,1)$ the merger starts are
$0$ and $1$. At $0$ the mark is $x_1y_0$ and the final coefficient
degree is zero. At $1$ the mark is $1$ and the final coefficients give
$x_0y_0$, $x_0y_1+x_1y_0$, $x_1y_1$. These four vectors give the
ambient basis, and the last three span the content ideal in this degree.
\end{example}

\section{An integral trace on root partitions}\label{sec:trace}

For an ordered list with index set $I$, abbreviate $d=d_I$,
$\bD=\bD(I)$. Write $\Symb_{d,s}(k)$ for the symmetric polynomials in
$z_1,\ldots,z_d$ with degree at most $s-1$ in each individual variable.
This is a finite free module over $k$ with basis the sums of distinct
monomials in each permutation orbit. Indeed invariance means that
coefficients are constant on orbits, even in positive characteristic.

For an ordered partition $E=(E_i)_{i\in I}$ of $\{1,\ldots,d\}$ with
$|E_i|=m_i$, let $H(E)$ denote evaluation of $H\in R_I$ at the coefficients
of the monic polynomials $\prod_{r\in E_i}(T-z_r)$. Put
\[
 \Delta(E)=\prod_{i<j}\prod_{r\in E_i,\ t\in E_j}(z_t-z_r),
 \qquad \Delta=\prod_{r<t}(z_t-z_r).
\]
The order on blocks used here can be chosen independently of merger
priorities. Interchanging two adjacent blocks changes the following sum
by the fixed sign $(-1)^{m_im_j}$.

\begin{lemma}\label{lem:trace}
On degree $\bD$ the rule
\begin{equation}\label{eq:trace}
 \Tr_I(H)=\sum_E \frac{H(E)}{\Delta(E)}
\end{equation}
defines an integral map to $\Symb_{d,s}(\Z)$ over $\Z$, and hence a
$k$-linear map to $\Symb_{d,s}(k)$ over any $k$. It kills
$(L_I(s))_{\bD}$. The same partition sum vanishes for multidegrees
$b_i\le d-1-m_i$ for all $i$.
\end{lemma}

\begin{proof}
Work first over $\Z$. Multiplying \eqref{eq:trace} by $\Delta$ gives a
polynomial, since $\Delta/\Delta(E)$ is the signed product of the
within-block Vandermondes. Relabelling the roots permutes the terms
of \eqref{eq:trace}, so this numerator is alternating. Setting two
roots equal makes it zero over $\Z$. The distinct root differences
are nonassociate primes, whence their product divides the numerator.
For a root in block $i$, each substituted coefficient has individual
degree at most one in that root. In degree $\bD$ the numerator thus
has individual bound $D_i+m_i-1=s+d-2$. Division by $\Delta$ removes
$d-1$ degrees in each root and leaves the asserted bound. Under the
last hypothesis in the lemma the numerator has bound $d-2$ and
vanishes. These arguments give identities over $\Z$ before any
specialization of the coefficients. In particular the conclusion in
characteristic two follows from the integral identity.

Now take a product of $q=s+d-d_W$ coefficients of the $W$-subproduct
times a homogeneous multiplier reaching degree $\bD$. If some
$D_i-q<0$ for $i\in W$, no such multiplier exists. Otherwise move
the $W$ blocks together, changing only a fixed sign. Group the sum
by the union of their roots and all assignments outside $W$.
The $q$ selected coefficients depend only on this union, as do the
cross differences with the fixed outside blocks. Extract these common
factors. In the remaining partition sum on $W$, the coefficient
degrees in its blocks are
\[
 D_i-q=d_W-1-m_i .
\]
The vanishing just proved for the shorter root set gives zero.
This handles each generator and multiplier over $\Z$. The same
identities on integer monomials prove the result after arbitrary
base change, without interpreting denominators in $k$.
\end{proof}

\begin{lemma}\label{lem:unit}
For the chosen order put $p_i=\sum_{j<i}m_j$ and
\[
 \mu_I=\prod_{i\in I}x_{i,m_i}^{\,d-m_i-p_i}x_{i,0}^{\,p_i}.
\]
Let $c_0,\ldots,c_d$ be the full product coefficients in increasing
order. If $H$ is homogeneous of degree $s-1$ in $d+1$ formal variables,
then
\begin{equation}\label{eq:unit}
 \Tr_I\big(\mu_I H(c_0,\ldots,c_d)\big)
 =\pm H\big((-1)^de_d,(-1)^{d-1}e_{d-1},\ldots,-e_1,1\big),
\end{equation}
where the $e_j$ are the elementary symmetric polynomials in all roots.
The sign is independent of $H$.
\end{lemma}
\begin{proof}
The evaluation of $H$ is common to all partitions. The evaluation of
$\mu_I$ is a fixed sign times $\prod_i\prod_{r\in E_i}z_r^{p_i}$.
In the numerator after multiplication by $\Delta$ this shifts the
within-block determinant exponents to
$p_i,\ldots,p_i+m_i-1$. These consecutive ranges partition
$0,\ldots,d-1$. The signed sum is the Laplace expansion of the
Vandermonde determinant by these column groups. Each labelled partition
occurs once, with the shuffle sign from $\Delta/\Delta(E)$.
Cancelling $\Delta$ proves \eqref{eq:unit}.
\end{proof}

\begin{lemma}[Binary pairing]\label{lem:pair}
In the two-block notation of Section~2, the partition sum $\tau$
in bidegree $(n,m)$ induces a perfect pairing
\[
 (B/C)_{i,j}\ \times\ (B/C)_{n-i,m-j}\longrightarrow k,\qquad
 (u,v)\longmapsto\tau(uv)
\]
for every $0\le i\le n$, $0\le j\le m$. The partition sum also
vanishes on bidegree $(n-r,m-r)$ for every integer $r>0$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:trace} for $s=1$ to see that $\tau$ has constant
values and kills $C$ in bidegree $(n,m)$, and to obtain the vanishing.
The top binary quotient piece has the unique mark $x_m^n y_0^m$.
By Lemma~\ref{lem:unit} its trace is $\pm1$. Under the functional
encoding of Lemma~\ref{lem:marks}, $\tau$ is therefore $\pm E_{n,m}$,
since the leading slot of that polynomial has coefficient one and
corresponds to this mark.

Work over a field and extend it, if necessary, to obtain disjoint sets
$U,V$ of distinct scalars of sizes $m-j+i,n-i+j$. For each
$A\subseteq U$, $|A|=i$, and $D\subseteq V$, $|D|=j$, take the two
elements
\[
 \prod_{a\in A}F(a)\prod_{b\in D}G(b),
 \qquad
 \prod_{b\in V\sm D}F(b)\prod_{a\in U\sm A}G(a).
\]
The pairing matrix on the two lists is diagonal. For unequal choices
an $F$ and a $G$ evaluation share a point, forcing a zero factor in
$E_{n,m}$. For equal choices the two sets of evaluation points for
$F$ and $G$ are disjoint. All diagonal entries are nonzero.
The number of choices is
$\binom{m-j+i}{i}\binom{n-i+j}{j}$, the dimension of each piece by
Lemma~\ref{lem:marks}. This proves perfectness over the extension
and hence over the field. The matrix in the integral mark bases is
square and has nonzero determinant modulo every prime. Its determinant
is a unit of $\Z$, so the result holds over every $k$.
\end{proof}

\section{Detection by the right endpoint}\label{sec:detect}

Let $V_I(s)\subseteq R_I$ be the $k$-span of all history vectors whose
final intervals lie in $[0,s+d_I-1]$. Use the same definition on every
nonempty sublist and put $V_\emp(s)=k$. The containment of each original
interval in a final one gives
\[
 (V_I(s))_\ba=0\quad\text{unless}\quad 0\le\ba\le\bD.
\]
The next proposition is independent of the intersection formula.

\begin{proposition}\label{prop:detect}
In each degree $0\le\ba\le\bD$ the map
\begin{equation}\label{eq:detect}
 (V_I(s))_{\ba}\longrightarrow
 \Hom_k\big((R_I)_{\bD-\ba},\Symb_{d,s}(k)\big),\qquad
 H\longmapsto\big(K\longmapsto\Tr_I(HK)\big)
\end{equation}
is split injective. In particular $V_I(s)\cap L_I(s)=0$.
\end{proposition}

\begin{proof}
We first prove injectivity over every field, by induction on the number
of blocks. Fix a nonzero $H$ in the indicated source.

\smallskip
\noindent\textit{Disjoint intervals.}
This case includes one block. Order the intervals from left to right.
Because they lie in $[0,s+d-1]$ and are disjoint,
\[
 D_i-a_i=s+d-1-(a_i+m_i)\ \ge\ \sum_{j>i} m_j .
\]
Choose a particular labelled partition $E^*$ of the root indices.
Adjoin independent parameters $t_1,\ldots,t_d$ to the ground field,
and over the resulting rational function field put
\[
 K=\prod_i\left[
 x_{i,m_i}^{\,D_i-a_i-\sum_{j>i}m_j}
 \prod_{j>i}\prod_{r\in E_j^*} f_i(t_r)
 \right].
\]
Compute \eqref{eq:trace} first with formal roots $z_r$, then set
$z_r=t_r$. All denominators remain nonzero in this field. A surviving
partition must assign to the first block exactly its prescribed roots,
since any root from a later prescribed block would force a zero evaluation.
Inductively the earlier roots have been used, and the same argument
forces each subsequent assignment. In the surviving partition all
inserted evaluations are nonzero.

Moreover $H(E^*)$ is nonzero after the specialization. In each block,
setting the leading coefficient equal to one is injective on a fixed
homogeneous degree since its exponent is recoverable. The remaining
coefficients specialize, up to signs, to the elementary symmetric
polynomials in a separate set of independent parameters for each block.
These are algebraically independent, as their products have distinct
lexicographic leading monomials. Thus $\Tr_I(HK)\ne0$ over the extension.
If the trace had vanished on every multiplier over the original field
it would still vanish after extension, by linearity.

\smallskip
\noindent\textit{A meeting pair.}
Use the first pair selected in Definition~\ref{def:history}, with
notation $m,n,a,b,w$ as there. Write $I'$ for the list with the pair
merged, retaining the original labels by their union. The new block
has polynomial degree $m+n$, and the sum of all polynomial degrees
remains $d$. Lemma~\ref{lem:diag} and the construction of the history
basis give a unique expression
\[
 H=\sum_{w,u} u\,\iota(H_{w,u}),\qquad
 u\in\M_{a-w,b-w},\qquad H_{w,u}\in V_{I'}(s).
\]
Here $\iota$ is product substitution, and each $H_{w,u}$ has degree
$w$ in the merged block and the original degrees elsewhere.
Membership in $V_{I'}(s)$ follows because the final intervals after
this first step are exactly the final intervals in the original history.

Take the \emph{smallest} $w_0$ with a nonzero coefficient and choose
$u_0$ with $H_{w_0,u_0}\ne0$. Induction gives a complementary
multiplier $K'$ satisfying
\[
 \Tr_{I'}(H_{w_0,u_0}K')\ne0 .
\]
In the merged block $K'$ has degree $s+d-1-m-n-w_0$.
By Lemma~\ref{lem:pair} choose a polynomial $v$ of bidegree
$(n-a+w_0,m-b+w_0)$ such that
$\tau(uv)=\delta_{u,u_0}$ for every mark at $w_0$. The complementary
multiplier for $H$ will be $K=v\,\iota(K')$. For example, its degree
in the first block of the pair is
\[
 (n-a+w_0)+(s+d-1-m-n-w_0)=s+d-1-m-a .
\]
The other block gives $s+d-1-n-b$, as required.

Move the pair together in the trace order. Group partitions by the
union assigned to the pair and all outside assignments. In a term
\[
 u v\,\iota(H_{w,u}K')
\]
the substituted factor depends only on the union and the outside
assignments. The same is true for the cross differences involving
outside blocks. The inner sum left after extracting these factors is
the binary partition sum of $uv$. At $w=w_0$ it selects $u_0$.
At $w>w_0$ the bidegree of $uv$ is $(n-r,m-r)$ with $r=w-w_0>0$,
so the inner sum vanishes. There are no terms with $w<w_0$.
The remaining outside denominator is precisely that of the merged list.
Consequently
\[
 \Tr_I(HK)=\pm\Tr_{I'}(H_{w_0,u_0}K')\ne0.
\]
In particular no assertion about multiplication by $v$ preserving the
history summands is required. The computation extracts the substituted
factor before using the binary pairing.

\smallskip
\noindent\textit{Change of base.}
In fixed degrees both sides of \eqref{eq:detect} have finite free
integral models, using the history basis, ordinary monomials and
symmetric orbit sums. Their integral matrix reduces to the matrix just
considered over every prime field. Its Smith normal form therefore has
full column rank and only unit invariant factors. A left inverse over
$\Z$ remains a left inverse after arbitrary base change. Finally,
if $H\in V_I(s)\cap L_I(s)$ is homogeneous, every complementary
multiple belongs to $(L_I(s))_{\bD}$ and has zero trace by
Lemma~\ref{lem:trace}. Injectivity gives $H=0$, and both spaces
are graded.
\end{proof}

\section{A direct sum for the ambient ring}\label{sec:cut}

For every subset $B\subseteq I$ define the following $k$-submodule
of $R$ via multiplication in disjoint variable sets by setting
\[
 T_B=V_B(s)\otimes_k C_{I\sm B}^{\,s+d_B}.
\]
The power on the right is taken in $R_{I\sm B}$. Both tensor factors
are spanned by parts of bases of their respective rings, by construction
and Proposition~\ref{prop:left}. Their tensor product thus embeds in $R$.
In particular $T_I=V_I(s)$ and $T_\emp=C_I^s$.

\begin{proposition}\label{prop:cut}
For positive polynomial degrees one has
\begin{equation}\label{eq:cut}
 R=\bigoplus_{B\subseteq I}T_B,\qquad
 L_I(s)=\bigoplus_{B\subsetneq I}T_B .
\end{equation}
\end{proposition}
\begin{proof}
Consider a history vector with final labels $U_1,\ldots,U_\ell$ ordered
from left to right, starts $w_j$, and lengths $M_j=d_{U_j}$. Put
$p_j=\sum_{h<j}M_h$. The integers $w_j-p_j$ strictly increase because
$w_{j+1}\ge w_j+M_j+1$. Take $B$ to be the union of the initial
segment of labels for which $w_j-p_j<s$. When the initial segment
is nonempty its last interval ends at most at $s+d_B-1$. When the
remaining segment is nonempty its first interval starts at least at
$s+d_B$.

Every earlier interval is contained in its eventual final interval.
Hence throughout the construction the two sides of the cut were
separate. Projecting onto each side gives a history for that sublist,
since the first available pair chosen on that side is also the first
one under the restricted priority. Conversely, take any basis history
of $V_B(s)$ and any basis history of $C_{I\sm B}^{s+d_B}$. Their
intervals remain separated at this same threshold by
Proposition~\ref{prop:left}. The two histories interleave uniquely
by choosing at each step the higher priority of the two next pairs.
The final threshold condition recovers $B$, by strict increase of
$w_j-p_j$. The separate marks and final monomials give exactly the
product of the two basis vectors. This partitions the ambient basis,
proving the first direct sum.

If $B\subsetneq I$, putting $W=I\sm B$ in \eqref{eq:LS} gives
$T_B\subseteq L_I(s)$. The remaining summand $T_I$ has zero intersection
with $L_I(s)$ by Proposition~\ref{prop:detect}. This proves the second
direct sum.
\end{proof}

\begin{proof}[Proof of the positive-degree equality in Theorem~\ref{thm:main}]
For $\emp\ne W\subseteq U$ one has $C_U\subseteq C_W R_U$ by expanding
the product with the complementary factors. Thus $C_I^s\subseteq
L_S(s)R$ for every nonempty $S$.

Take an element in the intersection and remove its $T_\emp$ component,
which belongs to $C_I^s$. If some nonzero component remains, take $B$
maximal under inclusion among its remaining indices. For every other
remaining index $B'$ the set $W=B\sm B'$ is nonempty. In $R$ we have
\[
 T_{B'}\subseteq C_{I\sm B'}^{\,s+d_{B'}}
 \subseteq C_W^{\,s+d_{B'}}
 \subseteq C_W^{\,s+d_{B\cap B'}}
 \subseteq L_B(s)R .
\]
The third containment lowers the exponent and the last one uses
$B\sm W=B\cap B'$. Hence the $T_B$ component itself must belong
to $L_B(s)R$. This is impossible since
$T_B\subseteq V_B(s)\otimes_k R_{I\sm B}$, and extending the second
splitting in \eqref{eq:cut} for the list $B$ by the outside polynomial
variables keeps it direct. Thus the original element belongs to $C_I^s$.
\end{proof}

The ambient splitting need not express each $L_S(s)R$ as the sum of
the $T_B$ with $S\not\subseteq B$. For instance, take two linear
factors and $s=1$. In degree $(1,0)$ the intervals meet and the only
nonnegative merger start is zero. The whole piece is in $T_I$ and
also in $L_{\{1\}}(1)R$.

\section{Top classes and witnesses}\label{sec:top}

\begin{proof}[Proof of Theorem~\ref{thm:level} for positive degrees]
Apply Proposition~\ref{prop:cut} to the list $S$, which we now write
as $I$. The span $V_I(s)$ gives representatives forming a free basis
of $A=A_I(s)$, finite by the singleton bounds. The map
\eqref{eq:detect} factors through the map \eqref{eq:detection} followed
by precomposition with the quotient on the multiplier space and
postcomposition with the induced top trace. Indeed, multiplication
by a representative of zero in either argument gives an element of
$(L_I(s))_{\bD}$. A left inverse of the composite gives a left inverse
of \eqref{eq:detection} by composition. Taking $\ba=\bD$ in
\eqref{eq:detect} shows that $\Tr_I$ on $A_{\bD}$ is injective, since
the only multipliers in degree zero are scalars.

For surjectivity use \eqref{eq:unit}. A basis of $\Symb_{d,s}(k)$
is indexed by the weakly decreasing tuples
$s-1\ge\lambda_1\ge\cdots\ge\lambda_d\ge0$. With $\lambda_{d+1}=0$,
the product
\[
 \prod_{j=1}^d e_j^{\,\lambda_j-\lambda_{j+1}}
\]
has leading monomial $z_1^{\lambda_1}\cdots z_d^{\lambda_d}$ with
coefficient one. Its individual degree bound is $\lambda_1$.
Thus these products form a unitriangular basis relative to the orbit
sums. Each occurs up to sign in \eqref{eq:unit}, by taking
$H=c_d^{\,s-1-\lambda_1}\prod_{j=1}^d
c_{d-j}^{\,\lambda_j-\lambda_{j+1}}$ in coefficient notation.
Consequently the trace is an isomorphism on the top, and a basis is
\begin{equation}\label{eq:top}
 \left\{\mu_I\prod_{r=0}^d c_r^{\,b_r}\ \middle|\,
 b_r\ge0,\quad \sum_{r=0}^d b_r=s-1\right\}.
\end{equation}
There are $\binom{s+d-1}{d}$ such vectors.

Over a field the variables generate a nilpotent maximal ideal, since
the quotient by them is the field and each block is truncated. Its
annihilator is graded. A nonzero homogeneous class below the top
has a nonzero product with a complementary class of positive degree by
\eqref{eq:detection}, so it cannot be in the socle. All top classes
are annihilated by every variable by the singleton bounds. This proves
the socle assertion and the criterion for type one.
\end{proof}

\begin{proposition}\label{prop:witness}
For each nonempty positive-degree list $B$ there is a monomial $P_B$
in every $L_U(s)R_B$ with $\emp\ne U\subsetneq B$, but outside
$L_B(s)$.
\end{proposition}
\begin{proof}
Let $c_{d_B}$ be the leading coefficient of the product on $B$ and take
$P_B=\mu_B c_{d_B}^{s-1}$. By \eqref{eq:unit} it has trace $\pm1$.
For a proper nonempty $U\subsetneq B$ choose any $i\in U$. Since
$d_B-d_U\ge1$, the $i$th degree of $P_B$ satisfies
\[
 s+d_B-1-m_i\ge s+d_U-m_i .
\]
Hence the singleton summand $C_{\{i\}}^{s+d_U-m_i}$ of $L_U(s)$
already contains $P_B$ after extension.
\end{proof}

\section{Generic constants and primary ideals}\label{sec:constants}

Return to $m_i\ge0$. A factor of degree zero here is a new
indeterminate $\alpha_j$. This independence is used throughout the reduction.

\begin{lemma}\label{lem:constant}
For $S=Q\sqcup H$ with $Q\subseteq P$ and $H\subseteq J$ one has
\begin{align}
 L_S(s)&=L_Q(s)R_S+\sum_{j\in H}(\alpha_j^{\,s+d_Q})R_S,\label{eq:reduce}\\
 A_S(s)&\cong A_Q(s)\otimes_k
     \bigotimes_{j\in H} k[\alpha_j]/(\alpha_j^{\,s+d_Q}).\label{eq:tensor}
\end{align}
\end{lemma}
\begin{proof}
Write a nonempty $W\subseteq S$ as $U\sqcup V$ with
$U\subseteq Q$, $V\subseteq H$. Since
$C_W=(\prod_{j\in V}\alpha_j) C_U$ and $d_W=d_U$, the summand for
$W$ lies in the one for $U$ whenever $U\ne\emp$. If $U=\emp$,
the summand is the principal ideal of $\prod_{j\in V}\alpha_j^{s+d_Q}$,
contained in each corresponding constant singleton summand.
All the retained summands occur in the defining sum. This proves
\eqref{eq:reduce}, and the quotient presentations in disjoint
variables give \eqref{eq:tensor}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:level}]
Put $q=s+d_Q$ in \eqref{eq:tensor}. Take $A_\emp(s)=k$ with its
single piece in empty degree, of rank one. The truncated factors have
the monomial bases $1,\alpha_j,\ldots,\alpha_j^{q-1}$ and multiplication in
complementary degrees identifies their products with the top generator.
The top bound for every constant block is $q-1$. Thus in fixed
multidegrees the multiplication map is identified with the one for
$A_Q(s)$ using the unique constant monomial in each degree.
This proves split injectivity and the rank formula. Over a field the
annihilator of all the constant variables consists precisely of the
multiples of $\prod_{j\in H}\alpha_j^{q-1}$ by elements of $A_Q(s)$.
Imposing annihilation by the remaining variables gives
\[
 \Soc A_S(s)=(\Soc A_Q(s))\prod_{j\in H}\alpha_j^{q-1},
\]
where the socle of $k$ is $k$. The type is one exactly when $s=1$
or $d_Q=0$.
\end{proof}

\begin{corollary}\label{cor:perfect}
Over any $k$ the map \eqref{eq:detection} is an isomorphism when
$s=1$. The product pairings in complementary degrees are then perfect
over $\Z$ and after every base change.
\end{corollary}
\begin{proof}
Over $\Z$ the top piece has rank one. Applying split injectivity in
both complementary degrees shows that the two pieces have equal rank.
A split injection between free abelian groups of the same finite rank
is an isomorphism. The bases in Theorem~\ref{thm:level} transport
the pairing matrix to any $k$.
\end{proof}

\begin{proof}[Intersection and irredundancy in Theorem~\ref{thm:main}]
Each mixed term contains the retained positive term on its positive
part by \eqref{eq:reduce}. Each term with only constants and at least
two blocks contains a retained constant singleton. We can therefore
remove all such terms simultaneously. Extending the positive-degree
intersection by the independent variables $\alpha_j$ gives $C_P^s R$,
since membership in an extended ideal can be tested on each coefficient
of the monomials in these variables. This includes the case $P=\emp$.
Membership in all constant singleton terms requires exponent at least
$s$ in each $\alpha_j$. Hence the remaining intersection is
\[
 C_P^s R\ \cap\ \Big(\prod_{j\in J}\alpha_j^s\Big)R
 =\Big(\prod_{j\in J}\alpha_j^s\Big) C_P^s R=C_I^s.
\]

For a retained positive term indexed by $B$, multiply $P_B$ of
Proposition~\ref{prop:witness} by
$\prod_{i\in I\sm B}x_{i,m_i}^{s+d_I}$.
The new monomial still misses $L_B(s)R$, by coefficientwise membership
in the outside variables. It satisfies all proper nonempty sublist
terms on $B$. Every other term meeting the outside contains a singleton
power on such an outside block with exponent at most $s+d_I$.

For a retained constant term indexed by $j$, use
$\prod_{i\in I\sm\{j\}} x_{i,m_i}^{s}$. It has no $\alpha_j$ factor.
It satisfies all terms with a nonempty positive part, since its
positive factor is the $s$th power of the leading coefficient of the
positive product. Every other purely constant term contains an
applicable singleton power. These two witnesses establish
indispensability in the original family.
\end{proof}

\begin{proof}[Primary ideals in Theorem~\ref{thm:main}]
Fix $S\ne\emp$ and write $A=A_S(s)$. The quotient by $L_S(s)R$
is $A[Y]$ in the outside variables $Y$. The internal variables generate
a nilpotent ideal $\ideal$ of $A$, by the singleton bounds, with
$A/\ideal=k$. In particular the inclusion of constants $k\to A[Y]$
is split. If $A[Y]$ has only nilpotent zero divisors, then so does $k$.

Conversely suppose every zero divisor of $k$ is nilpotent. For
$h\in A[Y]$, separate off the terms with coefficients in $\ideal$
by writing it as a polynomial over $k$ plus an element of $\ideal[Y]$.
In the polynomial over $k$ remove all terms with nilpotent coefficients.
This gives $h=g+n$ where $n$ is nilpotent, since it is a finite sum
of commuting nilpotents. If $g=0$ the element $h$ is nilpotent.
Otherwise, for any monomial order on the outside variables, the leading
coefficient of $g$ is a non-zero-divisor in $k$. It acts injectively
on $A$ by the freeness in Theorem~\ref{thm:level}. Comparing leading
terms now shows that multiplication by $g$ is injective on $A[Y]$.
If $hx=0$ and $n^r=0$, then $g^r x=(-n)^r x=0$, so $x=0$.
Thus every zero divisor in $A[Y]$ is nilpotent.

The radical of $L_S(s)R$ is the sum of the ideal of the internal
variables and $(\sqrt{(0)_k})R$, since quotienting by the internal
variables leaves $k[Y]$, whose nilradical consists of polynomials
with nilpotent coefficients. Distinct $S$ give distinct radicals
because $k$ is nonzero. This finishes the proof.
\end{proof}

\begin{example}
Take degrees $(1,1,2)$, write the coefficient blocks as $x,y,z$,
and take $s=2$. The deepest quotient has top multidegree $(4,4,3)$
and type $5$ over any field. The witness in the indicated order is
$x_1^4 y_0 y_1^3 z_0^2 z_2$. Adjoining one independent constant
factor $a$ gives one further indispensable term $(a^2)$.
The quotient on all four blocks in \eqref{eq:tensor}
has a factor $k[a]/(a^6)$. The exponent here comes from $d_Q=4$
in the mixed term.
\end{example}

\section*{Finite checks and scope}

As a separate check, for selected block degrees and powers we formed the
multihomogeneous pieces directly from the coefficient convolutions.
In each piece, products of the required coefficients times complementary
monomials give generator rows. We tested containment of the left side
of \eqref{eq:main} in the intersection and compared their cardinalities.
Over $\mathbb F_2$, $\mathbb F_3$ and $\Z/4\Z$, the standard dot
product identifies a finite free module with its character dual via
a primitive additive character of the coefficient ring. Thus the size
of an intersection is the size of the ambient module divided by the
size of the sum of the annihilators. For $\Z/4\Z$, unit pivots were
eliminated first and the remaining even equations were solved modulo
two after division by two.

For reproducibility the boxes below are inclusive and were used over
each of the three rings. A scalar bound in the last column applies to
every coordinate.
\begin{center}
\begin{tabular}{@{}lcl@{}}
\hline
Polynomial degrees & $s$ & Coefficient multidegrees $\ba$\\
\hline
$(1,1,1)$ & 2 & $0\le a_i\le4$\\
$(1,2,1)$ & 1 & $0\le\ba\le(4,3,4)$\\
$(1,2,1)$ & 2 & $0\le a_i\le4$\\
$(1,1,1,1)$ & 1 & $0\le a_i\le3$\\
$(1,0,1,0)$ & 2 & $0\le\ba\le(3,4,3,4)$\\
$(0,0,0)$ & 2 & $0\le a_i\le3$\\
$(1,2,1)$ & 3 & $3\le a_i\le5$\\
$(1,1,1,1)$, $(1,1,0,1)$ & 2 & $2\le a_i\le4$\\
$(2,2,1)$, $(2,1,1,1)$ & 1 & $1\le a_i\le3$\\
\hline
\end{tabular}
\end{center}
All $4{,}101$ ring and multidegree cases agreed, including $1{,}152$
in which the common submodule was nonzero and proper. The cases with
constant blocks included comparison with the reduced intersection.
In a further check, the top witness of
Proposition~\ref{prop:witness} was tested for nonmembership in the
deepest term over all three rings, for $s=1,2$ and degrees
$(1)$, $(2)$, $(1,1)$, $(1,2)$, $(1,1,1)$, $(1,2,1)$, $(1,1,1,1)$.
All $42$ tests agreed.

We separately tested the socle assertion over $\mathbb F_p$ for
$p=2,3,5$ using exponent vectors. For each multidegree in the full
box we computed the kernel of multiplication by all variables taken
together, with target the direct sum of the next pieces. We used the
three linear factors with $s=1,2,3$, degrees $(1,1,2)$ with $s=1,2$,
four linear factors with $s=1$, and degrees $(1,0,1)$ and $(0,0,0)$
with $s=2$. Among the $1{,}992$ maps on these $24$ algebras every
kernel below the top was zero. For the three linear factors the
lengths were $96,660,2610$ and the top dimensions were $1,4,10$,
respectively. All top dimensions agreed with Theorem~\ref{thm:level}.
The proofs are independent of these finite checks.

\section*{Contributions and status}
a1gaoshanlaiyige participated in the research and verification of the
notes on coefficient ideals in
\href{https://doi.org/10.5281/zenodo.25698497}{Zenodo 10.5281/zenodo.25698497}.
OpenAI Codex (GPT-6) reconstructed and extended the arguments,
prepared this manuscript and performed the computational checks.
This preprint is primarily AI-generated. Only part of the work has
been checked and understood by a human. It has not been externally
peer reviewed. No priority claim is made.
The original manuscript text is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Code retains its original licensing terms.

\end{document}